\documentclass[11pt,a4paper]{article}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{22,63,101}
\usepackage[colorlinks=true,allcolors=inkblue]{hyperref}
\hypersetup{pdftitle={Approximate Nash equilibria in quitting games},
            pdfauthor={Dimitris Moustakas},
            pdfsubject={Independent stopping times and continuation payoffs}}
\newtheorem{theorem}{Theorem}
\newtheorem*{corollary}{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathcal T}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\reg}{\operatorname{Reg}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\numberwithin{equation}{section}
\begin{document}

\begin{center}
  {\LARGE\bfseries Approximate Nash equilibria in quitting games\par}
  \vspace{.7em}
  {\large Dimitris Moustakas\par}
  \vspace{.35em}
  {\small 12 December 2026\par}
\end{center}

\begin{abstract}
We prove that every quitting game with finitely many players admits
an $\eps$-Nash equilibrium in independent strategies for every $\eps>0$.
The payoffs for simultaneous quitting and for perpetual continuation
are arbitrary. It follows that every such game has a uniform equilibrium
payoff. If some player weakly prefers quitting alone to seeing
another specified player quit alone, a single profile with a finite
common deadline works for every payoff at perpetual continuation.
The proof turns a hypothetical positive lower bound on regret into
a function of continuation payoffs that increases strictly at every
Nash transition with positive absorption. For each component of a
superlevel set, we use Brouwer degree to count the one-stage equilibria
with payoffs in the same component. We then follow the sum of these
degrees as the level varies and components merge. The only equilibrium
that can account for a change in this sum is the one in which all
players continue. On the other hand, we can count the components on
which this equilibrium is strict. The comparison of the two counts
yields a contradiction.
\end{abstract}

\section{Introduction and result}\label{sec:intro}

At each date the players simultaneously choose whether to quit or
continue. The first nonempty set of quitters determines everyone's
payoff. If no one ever quits, a separate payoff vector applies.
Can the players choose their quitting dates independently so that
no player can gain more than $\eps$ by changing her date?
Solan posed the question for more than three players as
Problem~251* in \cite{problem}.

If all players must quit by a given date, Nash's theorem applies to
the resulting finite game. But a player who quits at the deadline
may prefer to wait one more date. Whenever the earliest opponent
quits at the deadline, waiting changes the set of quitters by
removing the deviator from the tie. The probability of this event
need not be small merely because the deadline is late. We will impose
deadlines only on prescribed play and retain every unilateral deviation.

\subsection{The game}

Let $I=\{1,\ldots,n\}$ be a finite nonempty player set. For each
nonempty $S\subseteq I$ there is a payoff vector $r_S\in\R^n$.
Write $x\in\R^n$ for the payoff under perpetual continuation.
Set $\T=\N\cup\{\infty\}$, where $\N=\{1,2,\ldots\}$. Player $i$
privately samples a date $T_i\in\T$. If $T=\min_i T_i<\infty$,
the payoff vector is $r_{\{i:T_i=T\}}$. If $T=\infty$, it is $x$.

This representation includes all behavioral strategies in the game
without a public randomization device. At each date there is only one
history at which the game is still in progress. A player can sample
in advance the first quit prescribed by her private randomization
along this history. Conversely, a law of $T_i$ can be played by using
its conditional quit probabilities given $T_i\ge t$ at each date $t$
where the conditioning event has positive probability.

For a product law $P=\bigotimes_{i\in I}P_i$ on $\T^I$, let $u_i^x(P)$
be the expected payoff to $i$. Use $u_i^x(t,P_{-i})$ when $i$ chooses
the pure date $t$. Define
\[
  \reg_x(P)=\max_{i\in I}
  \left\{\sup_{t\in\T} u_i^x(t,P_{-i})-u_i^x(P)\right\}.
\]
The supremum covers all unilateral deviations by linearity in the
deviating law. A profile is an $\eps$-Nash equilibrium if
$\reg_x(P)\le\eps$. It has a \emph{common deadline} if some finite $H$
satisfies $\Pr_P(T_i\le H)=1$ for every $i$.

\begin{theorem}\label{thm:main}
For every terminal table $(r_S)_{\varnothing\ne S\subseteq I}$,
every $x\in\R^n$ and every $\eps>0$, there exists a product law $P$
with $\reg_x(P)\le\eps$.
If there are distinct players $j,k$ with
\begin{equation}\label{eq:comparison}
                r_{\{j\}}^j\ge r_{\{k\}}^j ,
\end{equation}
then for every $\eps>0$ there is a product law $P$ with a common
deadline such that $\reg_x(P)\le\eps$ simultaneously for all $x\in\R^n$.
\end{theorem}

For the uniform criterion, let the stage payoff be $x$ through the
first quitting date and $r_S$ thereafter, where $S$ is the set of
first quitters. If nobody quits, every stage pays $x$. Write
$\gamma_N(P)$ for the expected average payoff over the first $N$ stages.

\begin{corollary}[Uniform equilibrium]
Every quitting game has a uniform equilibrium payoff $v\in\R^n$.
That is, for each $\eps>0$ there are a product law $P$ and a horizon
$N_0$ such that for every $N\ge N_0$, every player $i$ and every
alternative date law $Q_i$,
\[
  \norm{\gamma_N(P)-v}\le\eps,\qquad
  \gamma_N^i(Q_i,P_{-i})\le\gamma_N^i(P)+\eps .
\]
\end{corollary}

\begin{proof}
The uniformity step is due to Solan and Vieille
\cite[Proposition~2.13]{sv}. Fix $P$. The stage-$k$ payoff is the
terminal payoff obtained by replacing every date at least $k$ by
$\infty$. The probability of changing any prescribed date is at most
$a_k=\sum_j\Pr_P(k\le T_j<\infty)$, which tends to zero. Under a
deviation, the same bound applies to the opponents, and the deviator's
truncated law is itself admissible. If all payoffs lie in an interval
of length $M$, truncating the prescribed dates thus costs at most
$Ma_k$ on each side of the payoff comparison. The expected gain at
stage $k$ is at most $\reg_x(P)+2Ma_k$ for every deviation. Averaging
gives a bound of $\reg_x(P)+o(1)$ uniformly over deviations, and
$\gamma_N(P)\to u^x(P)=(u_i^x(P))_{i\in I}$.

By Theorem~\ref{thm:main}, choose $P_m$ with $\reg_x(P_m)\le 1/m$.
The vectors $u^x(P_m)$ lie in the compact convex hull of $x$ and
the terminal payoffs. Let $v$ be a subsequential limit. Choose $m$
along this subsequence with $1/m$ and $\norm{u^x(P_m)-v}$ both below
$\eps/2$. Then $P=P_m$ satisfies both inequalities for all sufficiently
large $N$.
\end{proof}

\subsection{Related work and proof strategy}

The three-player case follows from Solan's work on absorbing games
\cite{solan99}. Solan and Vieille \cite{sv} studied the dynamics of
one-stage equilibria as the continuation payoff varies and proved
existence under restrictions on the payoff table. Simon \cite{simon}
developed a topological approach to these dynamics. Solan and Solan
\cite{ss} used linear complementarity to prove existence with public
randomization and to obtain sufficient conditions for existence in
independent strategies. Ashkenazi-Golan, Krasikov, Rainer and Solan
\cite{akrs} described limits of equilibrium play by absorption paths
that allow both continuous absorption and jumps.

An earlier version of this paper was made publicly available on
\href{https://github.com/dimitrismoustakas/ai-assisted-mathematics/commit/1e38c25488ffca9e83ed3c437e2b6c9499f44b7f}{GitHub}
on 14 December 2026. Later that day, Otte~\cite{otte} submitted a
paper to Hexagon establishing the existence of approximate equilibria
in quitting games by a different argument and obtaining quantitative
bounds on the period of equilibrium strategies.

We work with the entire correspondence of one-stage equilibria. Fix a
continuation payoff $w$ and let $p$ be a one-stage equilibrium when
survival of the first date gives the players $w$. Denote the resulting
payoff by $H_p(w)$. We refer to the transition from $w$ to $H_p(w)$
as a \emph{Nash transition}. Several players may quit simultaneously.
The case of zero absorption has to be treated separately. If every
player weakly prefers $w$ to the payoff from quitting alone, it is an
equilibrium for all players to continue. In this case $H_p(w)=w$.

Suppose that regret under common deadlines were bounded away from
zero. In Sections~\ref{sec:blocks} and~\ref{sec:increase} we use this
bound to construct a function of continuation payoffs. The value of
the function at $H_p(w)$ is strictly greater than its value at $w$
whenever $p$ has positive absorption. Thus, at a maximizer of the
function, the only possible one-stage equilibrium is the one in which
all players continue. Starting at the maximum level, we lower the level
and examine what happens to the connected components of the superlevel
sets.

Fix one such component and take any continuation payoff in it. We
count, using Brouwer degree, those one-stage equilibria whose payoffs
lie in this component. The choice of continuation payoff within the
component does not affect the degree. Now suppose that $d$ components
merge into one. For equilibria with positive absorption, we simply add
the contributions from the $d$ components. If at the merger each player
strictly prefers to continue when the other players continue, there is
a correction to make: the equilibrium in which everyone continues
enters the count $d$ times before the merger but only once after it.
In this way we obtain a bound on the sum of the degrees. Once the
superlevel set is the entire box of continuation payoffs, this bound
is violated.

\section{Finite blocks and common deadlines}\label{sec:blocks}

A single player can choose the better of quitting and waiting forever.
Assume henceforth that $n\ge2$. Subtract $r_{\{i\}}^i$ from every
payoff to player $i$, including $x_i$, and keep the same notation
for the centered payoffs. Regrets are unchanged. Write
$R_{\cdot i}=r_{\{i\}}$, so $R_{ii}=0$. Vector inequalities are
coordinatewise, and $\norm{\cdot}$ denotes the sup norm.

For a profile with a common deadline, every unilateral deviator faces
an opponent who quits by that deadline. Hence both prescribed and
deviating payoffs are independent of $x$. Define
\begin{align}
 G&=\inf_{P\text{ with a common deadline}}\reg_x(P),\label{eq:G}\\
 \mu_i&=\inf_{P_{-i}\text{ with a common deadline}}
           \ \sup_{t\in\T} u_i^x(t,P_{-i}).\label{eq:mu}
\end{align}
The opponents in \eqref{eq:mu} use independent date laws. Each row
has its own infimum. We need no joint profile attaining these values.

For $i\ne k$,
\begin{equation}\label{eq:solo}
                 \mu_i\le\max\{0,R_{ik}\}.
\end{equation}
Indeed, let $k$ choose uniformly among the first $m$ dates and let all
remaining opponents of $i$ choose $m+1$. Against every pure date of $i$,
the probability of tying with $k$ is at most $1/m$. Otherwise $i$
receives either zero or $R_{ik}$. Let $m$ tend to infinity.

\begin{proposition}\label{prop:deadline}
If $\min_i\mu_i\le0$, then $G=0$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} given Proposition~\ref{prop:deadline}]
Condition~\eqref{eq:comparison} gives $R_{jk}\le0$, so
\eqref{eq:solo} implies $\mu_j\le0$. Whenever $\min_i\mu_i\le0$,
the proposition gives the desired profiles for all $x$.

Suppose that every $\mu_i>0$. By \eqref{eq:solo}, every off-diagonal
entry of $R$ is positive. If $x\ge0$, waiting forever is an equilibrium.
Otherwise choose $j$ with $x_j<0$. Let $j$ choose uniformly among
the first $m$ dates and let everyone else wait forever. Player $j$
best responds. A different player $i$ receives $R_{ij}>0$ and can
improve only on a tie with $j$. Her gain from any deviation is at most
$\max\{0,r_{\{i,j\}}^i-R_{ij}\}/m$. Taking $m$ large proves the claim.
\end{proof}

\subsection{Payoff maps}

A block $P$ of length $m$ consists of independent laws on
$\{1,\ldots,m\}\cup\{\mathrm{pass}\}$. A player who passes never
quits within the block. The payoff on survival of the block is
$w\in\R^n$. Write $\tau_i$ for the probability that player $i$ passes,
and put
\[
 s(P)=\prod_i\tau_i,\qquad
 a(P)=1-s(P),\qquad \beta_i(P)=\prod_{j\ne i}\tau_j .
\]
Thus $a(P)$ is the probability of absorption and $\beta_i(P)$ is the
probability of survival if $i$ passes for sure.

Write $H_P(w)$ for the prescribed payoff vector and $B_P(w)_i$ for
the highest payoff player $i$ can obtain by choosing a date in the
block or passing. For a nonempty block,
\begin{equation}\label{eq:affine}
 H_P(w)=h_P+s(P)w,\qquad
 B_P(w)_i=\max\{k_i(P),\,b_i(P)+\beta_i(P)w_i\}.
\end{equation}
Here $h_P$ is the unconditional contribution from absorption,
$k_i(P)$ is the highest payoff from a finite date in the block,
and $b_i(P)$ is the unconditional contribution from opponents'
quits when $i$ passes. All these coefficients are independent of $w$.
For the empty block both maps are the identity and $s(P)=1$.
Both maps are monotone and $1$-Lipschitz. In particular the block
regret
\[
                      \rho_w(P)=\norm{B_P(w)-H_P(w)}
\]
is $2$-Lipschitz in $w$, uniformly over all finite blocks.

Let $PQ$ denote the block obtained by playing $P$ before $Q$, with
fresh independent draws. Each player can sample both dates at the
outset, using the second draw only after a pass. If a deviator passes
through $P$, the opponents' draws in $Q$ are independent of survival
through $P$. Consequently
\[
 H_{PQ}=H_P\circ H_Q,\qquad B_{PQ}=B_P\circ B_Q,\qquad
 s(PQ)=s(P)s(Q).
\]
In the second identity only coordinate $i$ of the continuation vector
is used in computing player $i$'s best payoff. The triangle inequality
and the Lipschitz bound for $B_P$ give
\begin{equation}\label{eq:compose}
               \rho_w(PQ)\le \rho_{H_Q(w)}(P)+\rho_w(Q).
\end{equation}

\subsection{Replacing a continuation by bounded dates}

For $\delta\ge0$, let $U_i=1+\max_{S\ne\varnothing} r_S^i$ and set
\[
 K=\prod_i[\mu_i-\delta,U_i],\qquad
 K^+=\prod_i[\mu_i-\delta,U_i+1].
\]
The extra unit in $K^+$ allows small positive translations. Choose
$D>0$ so that $\norm{z-z'}\le D$ whenever $z,z'$ are terminal payoff
vectors or points of $K^+$. In particular $G\le D$.

\begin{lemma}\label{lem:tail}
For every finite block $P$ and $z\in K^+$,
\begin{equation}\label{eq:tail}
                G\le \rho_z(P)+\delta+2D\sqrt{s(P)}.
\end{equation}
\end{lemma}

\begin{proof}
Abbreviate $s=s(P)$ and $\beta_i=\beta_i(P)$. Choose $h$ with
$\beta_h=\max_i\beta_i$. For every $i\ne h$, independence gives
\[
       \beta_i^2\le\beta_i\beta_h
              =s\prod_{j\notin\{i,h\}}\tau_j\le s .
\]
Thus at most one player can make survival substantially more likely
by deviating to a pass.

Fix $\xi>0$. After $P$, append independent opponents' dates with
a common deadline that hold the best payoff of $h$ to at most
$\mu_h+\xi$. Give $h$ any bounded date in this continuation. Call
the resulting tail $Q$. The concatenation has a common deadline.
For each player its best payoff allows every date in $\T$, since
passing through $Q$ already covers waiting beyond its deadline.

The prescribed payoff changes from $H_P(z)$ by at most $Ds$ in
each coordinate. The best payoff to $h$ rises from $B_P(z)_h$ by
at most $\beta_h(\delta+\xi)$, since $z_h\ge\mu_h-\delta$.
By \eqref{eq:affine}, every other best payoff rises by at most
$D\beta_i\le D\sqrt{s}$. Hence
\[
       G\le\reg_x(PQ)\le \rho_z(P)+Ds+\delta+\xi+D\sqrt{s}.
\]
Let $\xi$ decrease to zero and use $s\le\sqrt{s}$.
\end{proof}

\section{An increasing function of continuation payoffs}\label{sec:increase}

We now prove Proposition~\ref{prop:deadline} by contradiction.
Suppose
\begin{equation}\label{eq:contradiction}
                  \min_i\mu_i\le0,\qquad G>0.
\end{equation}
Fix $\delta\in(0,G/8)$ different from every $\mu_i$ and take $K,K^+,D$
as above. The set
\[
                E=\{w\in K:\min_i w_i\le0\}
\]
is closed and nonempty. The choice of $\delta$ ensures that no endpoint
of a coordinate interval of $K$ equals zero.

A one-date block is specified by a vector $p\in[0,1]^n$ of independent
quit probabilities. Write $\mathcal N(w)$ for the set of one-stage
Nash equilibria with continuation $w$. Thus $p\in\mathcal N(w)$ if
and only if $H_p(w)=B_p(w)$. The profile $p=0$, in which all
players continue, is a Nash equilibrium exactly when $w\ge0$.

For every $p$, one has $B_p(\mu)\ge\mu$. To see this, fix $i$ and
append opponents' laws as in \eqref{eq:mu} with best payoff at most
$\mu_i+\xi$. Against the combined opponents, player $i$'s best payoff
is at least $\mu_i$ by definition and at most $B_p(\mu)_i+\xi$ by
\eqref{eq:affine}. Let $\xi\downarrow0$. It follows that
\begin{equation}\label{eq:invariant}
 w\in K,\quad p\in\mathcal N(w)\quad\Longrightarrow\quad H_p(w)\in K.
\end{equation}
Indeed, writing $\one$ for the vector of ones, we have
\[
 H_p(w)=B_p(w)\ge B_p(\mu-\delta\one)
        \ge B_p(\mu)-\delta\one\ge\mu-\delta\one .
\]
The upper bound follows because $H_p(w)$ is a convex combination
of $w$ and terminal payoffs.

\subsection{The value of a finite prefix}

Let $L=8/G$ and $\sigma=(G/(4D))^2$. Define on $\R^n$
\begin{equation}\label{eq:value}
           F(w)=\inf_P\{L\rho_w(P)-a(P)\},
\end{equation}
where the infimum includes all finite blocks of all lengths and
the empty block. The function takes values in $[-1,0]$ and is
$2L$-Lipschitz. Its sign reflects the order of play. A continuation
at which a long prefix can absorb with little regret has a low
value of $F$.

\begin{lemma}\label{lem:prefix}
For every one-date block $p$ and every $w$ with $H_p(w)\in K^+$,
\begin{equation}\label{eq:prefix}
                F(H_p(w))-F(w)\ge\sigma a(p)-L\rho_w(p).
\end{equation}
\end{lemma}

\begin{proof}
Put $z=H_p(w)$. For $0<\xi<1$ take a finite block $P$ with
$L\rho_z(P)-a(P)\le F(z)+\xi$. Since $F(z)\le0$, it follows that
$\rho_z(P)\le 2/L=G/4$. By Lemma~\ref{lem:tail},
\[
          2D\sqrt{s(P)}\ge G-G/4-\delta>G/2,
          \qquad s(P)\ge\sigma.
\]
Use the concatenation $Pp$ in \eqref{eq:value}. Appending $p$
increases absorption by $s(P)a(p)$. By \eqref{eq:compose},
\begin{align*}
 F(w)&\le L\rho_w(Pp)-a(Pp)\\
     &\le L\rho_z(P)-a(P)+L\rho_w(p)-s(P)a(p)\\
     &\le F(z)+\xi+L\rho_w(p)-\sigma a(p).
\end{align*}
Let $\xi\downarrow0$.
\end{proof}

\subsection{Strict increase at the boundary of the waiting region}

At $w\ge0$ with $w_i=0$, player $i$ is indifferent between the two
actions if all others continue. Giving $i$ a small quit probability
may induce a different player to quit. We will need strict increase
along this move even when it fails to be a Nash transition.

\begin{lemma}\label{lem:smooth}
There exist a smooth function $f_0:\R^n\to\R$ and $\eta>0$ with
the following properties.
\begin{enumerate}
\item For $w\in K$ and $p\in\mathcal N(w)$,
\begin{equation}\label{eq:nash}
             f_0(H_p(w))-f_0(w)\ge\eta a(p).
\end{equation}
\item For $w\in K$ with $w\ge0$ and $w_i=0$, all sufficiently
small $t>0$ satisfy
\begin{equation}\label{eq:wall}
       w_t=(1-t)w+tR_{\cdot i}\in E,\qquad
       f_0(w_t)-f_0(w)\ge\eta t .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $0<b<1$ so that $3Lb<\sigma/2$. Let $\psi$ be a nonnegative
smooth function with compact support in $(b/2,b)^n$ and integral one.
Put
\[
               f_0(w)=\int_{\R^n} F(w+z)\psi(z)\,\mathrm{d}z .
\]
This is smooth by convolution. All estimates below hold for each
$d$ in the support of $\psi$.

Take a stage $p$ at $w$, write $s=s(p)$, $a=1-s$ and $v=H_p(w)$.
If $v\in K$ and $\rho_{w+d}(p)\le ab$, then $H_p(w+d)=v+sd\in K^+$
and Lemma~\ref{lem:prefix} gives
\begin{align}
 F(v+d)-F(w+d)
 &\ge F(v+sd)-F(w+d)-2Lab \notag\\
 &\ge (\sigma-3Lb)a . \label{eq:translated}
\end{align}
For $p\in\mathcal N(w)$ and $w\in K$, the first condition follows
from \eqref{eq:invariant}. Under translation by $d$, the prescribed
payoff to $i$ rises by $sd_i$ and the best payoff rises by at most
$\beta_i(p)d_i$. Their difference is at most
$(\beta_i(p)-s)d_i\le ab$. Integrating \eqref{eq:translated} proves
\eqref{eq:nash} with $\eta=\sigma/2$.

For the second assertion let only $i$ quit with probability $t$.
Then $a=t$, $v=w_t$, and $(w_t)_i=0$ since $R_{ii}=0$.
If $w_j=\mu_j-\delta$ for $j\ne i$, then $\mu_j\ge\delta>0$
and \eqref{eq:solo} implies $R_{ji}\ge\mu_j$. Thus no lower bound
of $K$ that binds at $w$ is violated by the move. The upper bounds
hold by convexity, so $w_t\in E$ for all sufficiently small $t>0$.

At the translated continuation $w+d$ and $t=0$, the advantage of
continuing over quitting is at least $b/2$ for every player. By
continuity and compactness of the support of $\psi$, continuing
remains strictly optimal for all players for small $t$, uniformly
in $d$. Only player $i$ incurs a loss, exactly $td_i$, since all
opponents of $i$ continue. We again have $\rho_{w+d}(p)\le ab$.
Integrating \eqref{eq:translated} proves \eqref{eq:wall}.
\end{proof}

\section{Components of superlevel sets}\label{sec:components}

We will lower the level of the function one vertex at a time.
The approximation used to do this must preserve strict increase
even at arbitrarily small probabilities of absorption.

\begin{lemma}\label{lem:pl}
There is a finite triangulation of $K$ and a continuous function
$f:K\to\R$, affine on each simplex, such that
\begin{enumerate}
\item the vertex values of $f$ are distinct and no vertex has
a zero coordinate,
\item \eqref{eq:nash} and \eqref{eq:wall} hold with $f$ in place
of $f_0$ and $\eta/2$ in place of $\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
The displacement of a Nash transition is at most $D a(p)$ in sup
norm. Indeed, conditional on absorption the payoff is a mixture
of terminal payoffs, and otherwise it is $w$. The displacement
in \eqref{eq:wall} is at most $Dt$. It therefore suffices to achieve
\begin{equation}\label{eq:lipschitz}
        |(f-f_0)(u)-(f-f_0)(w)|
              <\frac{\eta}{2D}\norm{u-w}\qquad(u\ne w\text{ in }K).
\end{equation}

Divide each coordinate interval into $m$ equal parts. There are
arbitrarily large $m$ for which no grid coordinate is zero. Indeed,
if the relative position of zero in an interval is rational with
reduced denominator $q$, we must avoid multiples of $q$. Each such
$q$ is at least two, so any sufficiently large prime works.
Triangulate each small box by ordering the fractional coordinates
in that box. These triangulations agree on shared faces.

Interpolate $f_0$ affinely from the vertices. Each full-dimensional
simplex has a chain of successive edges parallel to the $n$ distinct
coordinate directions. Thus each partial derivative of the interpolant
on that simplex is a difference quotient of $f_0$ along one such edge.
Uniform continuity of $\nabla f_0$ on $K$ shows that the gradient
error in the $\ell^1$ norm tends uniformly to zero over the simplices.
Choose $m$ so that this error is less than $\eta/(4D)$. With this
finite triangulation fixed, the affine gradients depend continuously
on the vertex values. Perturb the values to make them distinct while
keeping the error less than $\eta/(2D)$. Integrating along the
pieces of a segment inside individual simplices proves
\eqref{eq:lipschitz}.
\end{proof}

Fix $f$ and its triangulation. We consider both strict and weak
superlevel sets in $K$,
\[
                     X_c=\{f>c\},\qquad Y_c=\{f\ge c\}.
\]
For either type of set $X$, its components correspond to those of
the finite graph on the vertices belonging to $X$, with an edge
whenever two such vertices span a triangulation edge. Indeed, within
each simplex, set to zero the barycentric weights of vertices outside
$X$ and renormalize the remaining weights. Affinity ensures that a
positive total weight remains at every point of $X$. This operation
agrees on common faces. The segment to the resulting point stays in
$X$, giving a deformation retraction onto the subcomplex spanned by
the retained vertices. Connectivity in that subcomplex is determined
by its edges.

Call a component \emph{marked} if it meets $E$. Connectivity alone
does not determine whether a growing component has reached $E$.
The next lemma shows why the second inequality of
Lemma~\ref{lem:smooth} is needed.

\begin{lemma}\label{lem:mark}
For $X=X_c$ or $Y_c$, a component $C$ of $X$ is marked if and only
if it contains a vertex $v$ with $\min_i v_i<0$.
\end{lemma}

\begin{proof}
Suppose $C$ is marked. Maximize $f$ on the compact set
$\overline C\cap E$, taking the closure in $K$. A maximizer $w$
belongs to $C$. Indeed, it is in $X$ since its value is at least
that of a point in $C\cap E$, and $C$ is closed relative to $X$.

If $\min_i w_i=0$, choose $i$ with $w_i=0$. By
\eqref{eq:wall} for $f$, a short segment toward $R_{\cdot i}$ lies
in $E$, and every point on it other than $w$ has value greater than
$f(w)$. The entire segment belongs to $X$ and hence to $C$, a
contradiction. Thus $\min_i w_i<0$. If $w$ lies in the relative
interior of a positive-dimensional simplex, a short move toward its
highest vertex increases $f$ while preserving a negative coordinate.
This gives the same contradiction. Thus $w$ is a vertex. The converse
follows from the definition of $E$.
\end{proof}

\section{The self-degree of a component}\label{sec:degree}

For $p\in[0,1]^n$ let $g_i(w,p)$ denote the payoff from quitting
minus that from continuing at $w$ against $p_{-i}$. More explicitly,
write $p^{i,b}$ for $p$ with coordinate $i$ set to $b$. Then
\[
            g_i(w,p)=H_{p^{i,1}}(w)_i-H_{p^{i,0}}(w)_i .
\]
This is continuous in $(w,p)$ and $g_i(w,0)=-w_i$. Let $\Pi$ denote
coordinatewise projection onto $[0,1]^n$. For $q\in\R^n$ put
\[
         N_w(q)=\Pi\bigl(\Pi q+g(w,\Pi q)\bigr),\qquad
         D_w(q)=q-N_w(q).
\]
Every zero of $D_w$ belongs to the cube. Within the cube, the equation
$D_w(p)=0$ requires $g_i(w,p)\le0$ at $p_i=0$, equality at
$0<p_i<1$, and $g_i(w,p)\ge0$ at $p_i=1$. These are exactly the
one-stage Nash conditions.

Write $\deg(D,U,0)$ for the Brouwer degree of a continuous map $D$
on a bounded open set $U$ at zero, defined when $D$ has no zero on
$\partial U$. We use normalization, additivity, excision and homotopy
invariance. Appendix~\ref{sec:appendix} gives a derivation of the
properties needed here. With $\Omega=(-1,2)^n$ we have
\begin{equation}\label{eq:total}
                    \deg(D_w,\Omega,0)=1
                    \qquad(w\in K).
\end{equation}
Indeed, every zero of $q\mapsto q-\lambda N_w(q)$ belongs to
$[0,1]^n$ for $0\le\lambda\le1$, and at $\lambda=0$ the map is
the identity.

For an isolated compact group of equilibria at $w$, its degree is
$\deg(D_w,U,0)$ on any open neighborhood $U$ whose closure lies in
$\Omega$ and contains no other equilibria. Excision makes the choice
of $U$ immaterial. The empty group has degree zero.

Let $X$ be a strict or weak superlevel set and let $C$ be a component
of $X$. For $w\in C$ consider just the equilibria that return to $C$,
\[
                 \{p\in\mathcal N(w): H_p(w)\in C\}.
\]

\begin{lemma}\label{lem:self}
This group is isolated and compact, and its degree is independent
of $w\in C$.
\end{lemma}

\begin{proof}
Every equilibrium output at $w$ belongs to $X$ by
\eqref{eq:invariant} and \eqref{eq:nash} for $f$. Since $X$ has
finitely many components, $C$ is both open and closed relative to
$X$. Thus the group and its complement in $\mathcal N(w)$ are
disjoint compact sets.

Choose disjoint open neighborhoods of these two sets with disjoint
closures in $\Omega$. For all nearby $w'\in C$, each group stays
in its respective neighborhood. Otherwise, along a sequence
$w_j\to w$ we could extract equilibria $p_j\to p\in\mathcal N(w)$
violating this assertion. But $H_{p_j}(w_j)\to H_p(w)$ in $X$, so
membership in $C$ eventually agrees with that of the limit.
The degree on the first neighborhood is therefore locally constant
by stability under uniform perturbations of $D_w$. Connectedness
of $C$ proves the claim.
\end{proof}

Denote this \emph{self-degree} by $\iota_X(C)$ and put
\[
                  \tau(X)=\sum_{C\in\mathcal C(X)}\iota_X(C),
\]
where $\mathcal C(X)$ is the set of components of $X$.
If $X\subseteq Y$ are superlevel sets and a component $C'$ of $Y$
satisfies $C'\cap X=C$, then $\iota_Y(C')=\iota_X(C)$. Indeed,
at any $w\in C$ all equilibrium outputs belong to $X$, so the two
counts use exactly the same equilibria.

\paragraph{Crossing a vertex level.}
Let $v$ be a vertex, $c=f(v)$, $X=X_c$ and $Y=Y_c$. Call a component
of $X$ \emph{incident} to $v$ if it contains a vertex joined to $v$
by an edge. Let $\mathcal I$ be the set of incident components,
$d=|\mathcal I|$, and let $C_*$ be the component of $Y$ containing
$v$. Since $v$ is the only vertex added, the graph description in
\secref{sec:components} gives
\[
                  C_*\cap X=\bigcup_{C\in\mathcal I} C .
\]
Every other component of $Y$ meets $X$ in exactly one component
and retains its self-degree. When $d=0$, $C_*=\{v\}$ is new.

\begin{lemma}[Change in self-degree]\label{lem:merger}
With $\lambda=\one_{\{\min_i v_i>0\}}$, we have
\begin{equation}\label{eq:merger}
                    \tau(Y)-\tau(X)=\lambda(1-d).
\end{equation}
\end{lemma}

\begin{proof}
First consider $p=0$. If some $v_i<0$, then $D_v(0)\ne0$, so no
equilibrium near zero exists for $w$ close to $v$. If all $v_i>0$,
then $g_i(v,0)=-v_i<0$ for every $i$. For $w$ near $v$ and $q$
near zero the projection defining $N_w(q)$ therefore gives zero.
Thus $D_w(q)=q$ there, and $p=0$ has local degree one and output
$w$. These cases exhaust the possibilities by Lemma~\ref{lem:pl}.
In either case a fixed ball around zero contains no nonzero
equilibrium for all $w$ sufficiently close to $v$.

Although $v\notin X$, every nonzero equilibrium at $v$ has output
in $X$ by strict increase. This remains true for all nearby inputs
in $K$. Otherwise there would be $w_j\to v$ and nonzero equilibria
$p_j\in\mathcal N(w_j)$ with $f(H_{p_j}(w_j))\le c$. A subsequence
would converge to an equilibrium at $v$ outside the fixed ball,
contradicting strict increase.

For $C\in\mathcal I$, let $b_C$ be the degree at $v$ of the nonzero
equilibria with output in $C$. This degree persists at nearby inputs
by the proof of Lemma~\ref{lem:self}, applied outside the fixed ball
around zero. Each incident component contains points arbitrarily
close to $v$ along an edge. Evaluating its self-degree at such a
point, and that of $C_*$ at $v$, gives by additivity
\[
       \iota_X(C)=b_C+\lambda,\qquad
       \iota_Y(C_*)=\sum_{C\in\mathcal I} b_C+\lambda .
\]
Subtracting the sum of the old self-degrees from the new one cancels
all the $b_C$. The equilibrium in which everyone continues contributes
$\lambda$ once in $Y$ and $d$ times in $X$. This proves
\eqref{eq:merger}, including the case of an empty sum.
\end{proof}

\section{Counting unmarked components}\label{sec:finish}

\begin{proof}[Proof of Proposition~\ref{prop:deadline}]
Let $u(X)$ be the number of unmarked components of $X$. We show
that $u(X)-\tau(X)$ never decreases as the level falls. Between
vertex values the retained vertices and edges are unchanged, so
components correspond, their marks agree by Lemma~\ref{lem:mark},
and their self-degrees agree by evaluation at the same input.

At a vertex use the notation of Lemma~\ref{lem:merger} and let $m$
be the number of marked incident components. If some $v_i<0$, all
incident components meet $E$ near $v$, and $C_*$ is also marked.
Thus $u$ is unchanged, as is $\tau$ since $\lambda=0$.

If all $v_i>0$, exactly $d-m$ incident components are unmarked.
By Lemma~\ref{lem:mark}, $C_*$ is unmarked exactly when $m=0$.
Thus
\[
       u(Y)-u(X)=\one_{\{m=0\}}-(d-m),\qquad
       \tau(Y)-\tau(X)=1-d .
\]
Combining the two cases gives
\[
       [u(Y)-\tau(Y)]-[u(X)-\tau(X)]
            =\lambda\max\{m-1,0\}\ge0 .
\]

Above the highest vertex both counts vanish. At the lowest vertex
the weak superlevel set is $K$. It is connected and meets $E$, so
$u(K)=0$. Every equilibrium output lies in $K$, so its sole component
has self-degree one by \eqref{eq:total}. Hence
\[
                       0\le u(K)-\tau(K)=-1 .
\]
This contradiction proves $G=0$ whenever $\min_i\mu_i\le0$.
\end{proof}

\appendix
\section{Local degree}\label{sec:appendix}

We derive the properties of degree used in \secref{sec:degree}.
For the general theory see Benevieri, Furi, Pera and Spadini
\cite[Theorems~3.9 and~3.10]{degree}.

Let $U\subset\R^n$ be a nonempty bounded open set and let
$D:\R^n\to\R^n$ be continuous with $0\notin D(\partial U)$.
For this appendix use the Euclidean norm $|\cdot|$. Fix a smooth
nonnegative function $\varphi$ of integral one with compact support
in the open unit ball. Write
\[
          m=\min_{q\in\partial U}|D(q)|>0 .
\]
Choose a smooth $A$ with $\sup_{\overline U}|A-D|<m/4$, for instance
by convolution with a smooth kernel of sufficiently small support.
For $0<r<m/2$, set
\begin{equation}\label{eq:degree}
             \deg(D,U,0)=
             \int_U \varphi\bigl(A(q)/r\bigr)
                         \frac{\det DA(q)}{r^n}\,\mathrm{d}q .
\end{equation}
Here $DA$ denotes the derivative of $A$. We verify that this
formula, with $\varphi$ fixed throughout, has the required properties.

\paragraph{Independence of the approximation and scale.}
For a smooth family $B_t$ with $|B_t|>1$ on $\partial U$ for all
$t\in[0,1]$, the integral of $\varphi(B_t)\det DB_t$ is constant.
Indeed, write $a_j=\partial_{q_j}B_t$, $z=\partial_t B_t$ and
$J_j=\det(a_1,\ldots,a_{j-1},z,a_{j+1},\ldots,a_n)$. Then
\begin{equation}\label{eq:divergence}
 \partial_t\bigl(\varphi(B_t)\det DB_t\bigr)
          =\sum_{j=1}^n\partial_{q_j}\bigl(\varphi(B_t)J_j\bigr).
\end{equation}
For derivatives falling on $\varphi$, this is the determinant identity
$\sum_j a_j J_j=(\det DB_t)z$, valid also for singular matrices
by continuity. The terms differentiating $z$ give the time derivative
of the determinant. The remaining terms cancel in pairs by equality
of mixed partials and alternation of the determinant. Compactness
of $\partial U\times[0,1]$ makes all fluxes on the right vanish in
a common neighborhood of $\partial U$. Extending them by zero outside
$U$ and integrating each derivative gives zero.

For two choices of $(A,r)$ in \eqref{eq:degree}, interpolate the
approximations and the radii linearly and apply \eqref{eq:divergence}
to $B_t=A_t/r_t$. On the boundary $|A_t|>3m/4$ and $r_t<m/2$.
This proves independence of both choices.

\paragraph{Stability and homotopy invariance.}
For a map $D'$ uniformly close enough to $D$ on $\overline U$,
one can use the same smooth approximation and radius for both maps
in \eqref{eq:degree}. For example, take the approximation error for
$D$, the distance between the maps, and the radius each less than
$m/16$. The degrees agree. A continuous homotopy avoiding zero on
$\partial U$ thus has locally constant degree, hence constant degree
on its parameter interval.

\paragraph{Excision and additivity.}
Suppose finitely many disjoint open sets $U_j$ with closures in $U$
contain between them all zeros in $U$. On the compact complement
$\overline U\setminus\bigcup_j U_j$, the norm of $D$ has a positive
minimum. Choose the approximation error and the radius smaller than
one quarter of this minimum. The integrand in \eqref{eq:degree}
vanishes on the complement, and the same approximation and radius
work on each $U_j$. Thus
\[
                  \deg(D,U,0)=\sum_j\deg(D,U_j,0).
\]
In particular a map without zeros in $\overline U$ has degree zero.
Excision is the case of one smaller open set. Two neighborhoods
isolating the same compact group give the same degree by excising
to a smaller neighborhood in their intersection.

\paragraph{Normalization.}
If $D(q)=q$ and $0\in U$, take $A=D$ and $r$ small enough that
the ball of radius $r$ is contained in $U$. A change of variables
in \eqref{eq:degree} gives degree one. This also computes the local
degree whenever the map agrees with the identity near zero.

\paragraph{Acknowledgment.}
The author used OpenAI's Codex to help develop the argument based
on the degrees of superlevel set components, check steps of the proof,
and draft and revise the manuscript.


\begin{thebibliography}{9}
\small
\setlength{\itemsep}{.3em}

\bibitem{akrs}
G.~Ashkenazi-Golan, I.~Krasikov, C.~Rainer and E.~Solan.
\doi{10.1007/s10107-022-01807-6}{Absorption paths and equilibria in quitting games}.
\emph{Mathematical Programming} \textbf{203} (2024), 735--762.

\bibitem{degree}
P.~Benevieri, M.~Furi, M.~P.~Pera and M.~Spadini.
\href{https://arxiv.org/abs/2304.06463}{An introduction to topological degree in Euclidean spaces}.
arXiv:2304.06463 (2023).

\bibitem{otte}
W.~M.~Otte.
\href{https://hexagonmath.org/2612.02039v1}{Periodic approximate equilibria in $n$-player quitting games}.
Hexagon:2612.02039v1 (2026).

\bibitem{problem}
M.~Th.~Rassias.
\doi{10.4171/MAG/38}{Solved and unsolved problems}.
\emph{European Mathematical Society Magazine} \textbf{121} (2021),
58--67. Problem~251* by E.~Solan.

\bibitem{simon}
R.~S.~Simon.
\doi{10.1287/moor.1110.0524}{A topological approach to quitting games}.
\emph{Mathematics of Operations Research} \textbf{37} (2012), 180--195.

\bibitem{solan99}
E.~Solan.
\doi{10.1287/moor.24.3.669}{Three-player absorbing games}.
\emph{Mathematics of Operations Research} \textbf{24} (1999), 669--698.

\bibitem{ss}
E.~Solan and O.~N.~Solan.
\doi{10.1287/moor.2019.0996}{Quitting games and linear complementarity problems}.
\emph{Mathematics of Operations Research} \textbf{45} (2020), 434--454.

\bibitem{sv}
E.~Solan and N.~Vieille.
\doi{10.1287/moor.26.2.265.10549}{Quitting games}.
\emph{Mathematics of Operations Research} \textbf{26} (2001), 265--285.

\end{thebibliography}
\end{document}